\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26mm,top=25mm,bottom=27mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{tikz-cd}
\usepackage{fancyhdr}
\usepackage[unicode,bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{
  pdftitle={A five-element counterexample to the Eilenberg--Sch\"utzenberger problem for finite algebras},
  pdfauthor={},
  pdfsubject={Finite equational bases over finite and arbitrary algebras},
  pdfkeywords={universal algebra, finite basis problem, pseudovarieties, finite models}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\setlist[enumerate]{leftmargin=*,label=\textup{(\roman*)},itemsep=3pt,topsep=4pt}
\setlist[itemize]{leftmargin=*,itemsep=3pt,topsep=4pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\A}{\mathbf A}
\newcommand{\B}{\mathbf B}
\newcommand{\M}{\mathbf M}
\newcommand{\R}{\mathbf R}
\newcommand{\PP}{\mathbf P}
\newcommand{\two}{\mathbf 2}
\newcommand{\fl}[1]{#1^{\flat}}
\newcommand{\V}{\mathcal V}
\newcommand{\W}{\mathcal W}
\newcommand{\HH}{\mathcal H}
\newcommand{\Id}{\operatorname{Id}}
\newcommand{\HSP}{\mathsf{HSP}}
\newcommand{\Pf}{\mathsf{P}_{\mathrm{fin}}}
\newcommand{\defd}[1]{#1{\downarrow}}
\newcommand{\ee}[2]{[#1=#2]}
\newcommand{\INFB}{\mathrm{INFB}}
\newcommand{\INFBf}{\mathrm{INFB}_{\mathrm{fin}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\newcommand{\lab}[1]{\textup{\texttt{r#1}}}
\newcommand{\eqs}[2]{\lab{#1}--\lab{#2}}
\newcommand{\lean}[1]{\texttt{\small #1}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries A five-element counterexample to the\\[3pt]
Eilenberg--Sch\"utzenberger problem\\[3pt]
for finite algebras\par}
\end{center}
\begin{abstract}
We construct a five-element algebra $\A$ of finite signature for which
the finite members of $\HSP(\A)$ are defined, among finite algebras,
by 80 ordinary identities in at most three variables. Yet $\HSP(\A)$
has no finite equational basis. This gives a negative answer to the
general finite-algebra form of the Eilenberg--Sch\"utzenberger problem.
The construction uses distributive lattices attached to the vertices
of a directed graph. Every nonidentity edge embeds one lattice into
another, sending its top strictly below the target top. In finite
models the lattice sizes must therefore increase along such edges.
On infinite chains the same condition permits directed cycles.
For each $n\geq 1$ we obtain a countably infinite simple algebra
satisfying all $(n-1)$-variable identities of $\A$ but failing an
$n$-variable identity. Three variables are necessary for the finite
part. We give the full list of identities and a self-contained proof.
The main result has also been formalized in Lean.
\end{abstract}

\section{Introduction}\label{sec:intro}
For a finite algebra $\A$ of finite signature, suppose that a finite
set of identities defines the finite members of the variety generated
by $\A$ among all finite algebras of that signature. Must a finite
set of identities define the entire variety?

Eilenberg and Sch\"utzenberger asked on p.~417 of \cite{ES} whether
condition (12) implies condition (11) for finite monoids. They also
discussed passage to algebraic theories with finitely many operations
of finite arity. The question above is the general formulation recorded
by Jackson \cite[\S7.4]{J} and by Ham and Jackson \cite[\S1.2]{HJ}.
Sapir \cite{Sapir} proved the implication for finite semigroups
(see also \cite[\S1]{SW}). We give a negative answer
for algebras of general finite signature.

The choice of language on the finite side matters. Ham and Jackson
\cite[\S1.2 and Theorem~6.6]{HJ} obtained a negative answer to a variant allowing
first-order axioms. On arbitrary algebras a finite first-order
axiomatization of a variety entails a finite equational basis by
compactness. On finite algebras this argument is unavailable. In their
example the finite part is definable by a
$\forall^*\exists^*\forall^*$ sentence, yet admits no finite basis
even by pseudoequations. These include ordinary identities as a
special case. Here the finite axioms are ordinary identities throughout.

As Shaheen and Willard \cite[\S1]{SW} explain, Sapir's argument
imposes a necessary condition on any counterexample. It must be
inherently nonfinitely based and fail to have finite witnesses in
their sense. Shaheen and Willard prove the finite witness property
for certain algebras from finite group actions. Section~\ref{sec:bounds}
gives explicit bounds explaining the failure for our algebra.

\subsection{Conventions and result}
All algebras are nonempty and all basic operations are total, except
where the word \emph{partial} is used. The signature below has a
constant, so there is no interpretation on the empty set. An identity
is an equality of finite terms, required to hold for every assignment
of its variables. There is no
bound on term depth, and variables may be identified or replaced by
arbitrary terms, including constant terms.

Write $\V(\A)=\HSP(\A)$ for the class of homomorphic images of
subalgebras of powers of $\A$. Write $\mathsf{HS}\Pf(\A)$ when the
power must be finite and nonempty. Allowing the empty power makes no
difference, since its one-element algebra is a quotient of $\A$.
Let $\Id_k(\A)$ consist of all identities of $\A$ in at most $k$
distinct variables, including closed identities, and put
\[
  \W_k(\A)=\operatorname{Mod}\Id_k(\A)\quad(k\geq 0),\qquad
  \Id(\A)=\bigcup_{k\geq 0}\Id_k(\A).
\]

\begin{theorem}\label{thm:main}
The algebra $\A$ defined in Section~\ref{sec:algebra} has five elements,
one constant, three unary operations and seven binary operations.
It has the following properties.
\begin{enumerate}
\item\label{it:finite}
There is a set $\Sigma$ of 80 identities in at most three variables
such that for every finite algebra $\M$ of the same signature,
\[
  \M\models\Sigma
  \ \Longleftrightarrow\
  \M\in\W_3(\A)
  \ \Longleftrightarrow\
  \M\in\V(\A)
  \ \Longleftrightarrow\
  \M\in\mathsf{HS}\Pf(\A).
\]
No set of identities in at most two variables, even an infinite set,
defines this class among finite algebras.
\item\label{it:inf}
For every $n\geq 1$ there is a countably infinite simple algebra
$\B_n$, generated by $n$ elements, such that
\[
             \B_n\in\W_{n-1}(\A)\setminus\W_n(\A).
\]
Every proper subalgebra of $\B_n$ belongs to $\V(\A)$.
\end{enumerate}
In particular, $\V(\A)$ has no finite equational basis.
\end{theorem}

The last assertion follows directly from~\ref{it:inf}. A proposed
finite basis must hold in $\A$. If each of its identities uses at most
$k$ variables, then $\B_{k+1}$ satisfies them all and violates an
identity of $\A$. One can always take $k\geq 3$, so the same witness
satisfies $\Sigma$ as well.

\begin{lemma}\label{lem:birkhoff}
An algebra $\M$ belongs to $\V(\A)$ if and only if it satisfies every
identity of $\A$. If $\M$ and $\A$ are finite, membership is equivalent
to membership in $\mathsf{HS}\Pf(\A)$.
\end{lemma}
\begin{proof}
Identities are preserved by products, subalgebras and homomorphic
images. For the converse take one variable $x_b$ for each $b\in M$.
All term functions on these variables form a subalgebra of
$\A^{A^M}$. Send each term function to the value of a representing
term in $\M$ under $x_b\mapsto b$. This is well defined because two
representatives use only finitely many variables and their equality
holds in $\A$, hence in $\M$. Here every assignment to a finite
subset of variables extends to all variables since $A$ is nonempty. The resulting homomorphism is onto by
the projections. The index set $A^M$ is nonempty and is finite if
both carriers are finite.
\end{proof}

\subsection{How finiteness enters}
We use the flat extension of a partial algebra, following the method
of Jackson \cite[\S\S5, 7.4]{J}. Specifically, we use his pointed
semidiscriminator extension with the absorbing element named by a
constant. Removing the extra element from a flat model
reveals a graph of lattice embeddings. Two operations complete pairs
of edges to squares. Forward squares give well-defined transport to
a common sink in each finite component. Backward squares ensure that
distinct vertices arrive there with distinct images of their tops.
Maps to the two-element chain then produce enough coordinates to
represent the partial algebra. The infinite examples use a shift down
a chain. They admit a representation after any one of the designated
arrows is deleted. For each $n$, one $n$-variable identity detects
the full circuit of length $n$.

\section{The five-element algebra}\label{sec:algebra}
Let $\two=\{0<1\}$. On the four-element set $\{v_0,v_1,a,t\}$ we
first define a partial algebra $\R$. There are two kinds of labels.
For $i\leq j$ in $\two$ there is an edge $e_{ij}$ from $v_i$ to
$v_j$. For $k\leq i$ there is an element $x_{ik}$ in the lattice at
$v_i$. The two tables specify the labels.
\[
\begin{array}{c|ccc}
\text{edge}&e_{00}&e_{01}&e_{11}\\ \hline
\text{element}&v_0&a&v_1
\end{array}
\qquad
\begin{array}{c|ccc}
\text{lattice label}&x_{00}&x_{10}&x_{11}\\ \hline
\text{element}&v_0&t&v_1 .
\end{array}
\]
Thus a vertex is both its identity edge and the greatest element of
its lattice. These are roles in a single set. There are no sort or
relation symbols in the signature.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,every node/.style={font=\small}]
\node (x) at (0,0) {$v_0=x_{00}$};
\node (y) at (4,0) {$t=x_{10}$};
\node (z) at (4,1.15) {$v_1=x_{11}$};
\draw[-{Stealth},semithick] (x)-- node[above] {$f_a$} (y);
\draw[semithick] (y)--(z);
\node[anchor=west,align=left] at (5.6,0.58)
  {The map along $a$ sends the top of\\the first lattice below the top of the second.};
\end{tikzpicture}
\end{center}

The unary operations $s,r,p$ give the source, target and lattice
vertex, respectively. A dash means undefined.
\[
\begin{array}{c|cccc}
     &v_0&v_1&a&t\\ \hline
  s  &v_0&v_1&v_0&-\\
  r  &v_0&v_1&v_1&-\\
  p  &v_0&v_1&-&v_1
\end{array}
\]
The five partial binary operations are defined precisely on the
arguments displayed below, with the indices subject to the conditions
on their labels.
\begin{align}
  m(x_{ik},x_{i\ell})&=x_{i,\min(k,\ell)},&
  j(x_{ik},x_{i\ell})&=x_{i,\max(k,\ell)},\notag\\
  f(e_{ij},x_{ik})&=x_{jk}, \label{eq:table}\\
  D(e_{ij},e_{i\ell})&=e_{j,\max(j,\ell)},&
  B(e_{ji},e_{\ell i})&=e_{\min(j,\ell),j}.\notag
\end{align}
Write $f_e(x)$ for the partial term $f(e,x)$.

For any partial algebra $\PP$ of this type let $\fl{\PP}$ be its
\emph{flat extension}. Adjoin a new element $\bot$ as a constant.
Every previously undefined value becomes $\bot$, as does the value
of an operation with a $\bot$ argument. Add two binary operations
\[
 q(x,y)=
 \begin{cases}x&x=y,\\ \bot&x\neq y,\end{cases}
 \qquad
 g(x,y)=
 \begin{cases}y&x\neq\bot,\\ \bot&x=\bot.\end{cases}
\]
Both have $\bot$ absorbing in each argument. Our example is
\[
                         \A=\fl{\R}.
\]
The full operation tables appear at the end of Appendix~\ref{sec:list}.
We call an element \emph{nonzero} if it differs from $\bot$.
In any algebra of this signature put $G_a(x)=g(a,x)$. In a flat
extension, $G_a$ is the identity for every nonzero $a$, and
$G_\bot$ is constant with value $\bot$.

\section{The finite set of identities}\label{sec:identities}

\subsection{Auxiliary conditions on a partial algebra}\label{sec:horn}
For partial terms, $\ee{u}{v}$ says that both sides are defined
and have the same value. Write $\defd{u}$ for $\ee{u}{u}$. A term
with an undefined subterm is undefined. Set
\[
 E(x)\ \Longleftrightarrow\ \defd{s(x)},\qquad
 T(x)\ \Longleftrightarrow\ \defd{p(x)},\qquad
 V(x)\ \Longleftrightarrow\ \ee{s(x)}{x}.
\]
We also use $E,T,V$ for the corresponding sets. Elements outside
$E\cup T$ are allowed. In the following list, every equality of
partial terms is understood in the sense just specified. Each
conclusion separated by a comma gives a separate clause with the
same premises. Call the resulting 41 clauses $\HH$. We number them
in the order of their translations in Appendix~\ref{sec:list}.

\paragraph{Vertices and edges (\eqs{00}{08}).}
\begin{align*}
 E(x)&\ \Longrightarrow\ \defd{r(x)},\ V(s(x)),\ V(r(x)),\\
 \defd{r(x)}&\ \Longrightarrow\ E(x),\\
 T(x)&\ \Longrightarrow\ V(p(x)),\\
 V(x)&\ \Longrightarrow\ r(x)=x,\ p(x)=x,\\
 E(x)\land T(x)&\ \Longrightarrow\ V(x),\\
 s(x)=s(y)\land r(x)=r(y)&\ \Longrightarrow\ x=y.
\end{align*}

\paragraph{Lattices and transport (\eqs{09}{31}).}
Abbreviate $\ee{p(x)}{p(y)}$ by $P_{xy}$. Take the following eight
clauses first for $(h,h')=(m,j)$ and then for $(h,h')=(j,m)$.
\begin{align*}
 \defd{h(x,y)}&\ \Longrightarrow\ P_{xy},\\
 P_{xy}&\ \Longrightarrow\ p(h(x,y))=p(x),\\
 T(x)&\ \Longrightarrow\ h(x,x)=x,\\
 P_{xy}&\ \Longrightarrow\ h(x,y)=h(y,x),\\
 P_{xy}&\ \Longrightarrow\ h(x,h'(x,y))=x,\\
 P_{xy}\land P_{yz}&\ \Longrightarrow\ h(x,h(y,z))=h(h(x,y),z),\\
 P_{xy}\land P_{yz}&\ \Longrightarrow\ h(x,h'(y,z))=h'(h(x,y),h(x,z)),\\
 s(x)=p(y)\land P_{yz}&\ \Longrightarrow\
          f_x(h(y,z))=h(f_x(y),f_x(z)).
\end{align*}
The remaining seven clauses of this group govern the greatest
elements and the domains and injectivity of the maps $f_x$.
\begin{align*}
 T(x)&\ \Longrightarrow\ m(x,p(x))=x,\ j(x,p(x))=p(x),\\
 \defd{f_x(y)}&\ \Longrightarrow\ s(x)=p(y),\\
 s(x)=p(y)&\ \Longrightarrow\ p(f_x(y))=r(x),\\
 T(x)&\ \Longrightarrow\ f_{p(x)}(x)=x,\\
 f_x(y)=f_x(z)&\ \Longrightarrow\ y=z,\\
 f_x(s(x))=r(x)&\ \Longrightarrow\ x=s(x).
\end{align*}

\paragraph{Completing squares (\eqs{32}{40}).}
Write $d=D(x,y)$, $d'=D(y,x)$, $b=B(x,y)$, $b'=B(y,x)$.
\begin{align*}
 \defd{d}&\ \Longrightarrow\ s(x)=s(y),\\
 s(x)=s(y)&\ \Longrightarrow\ s(d)=r(x),\ r(d)=r(d'),\\
 s(x)=s(y)\land s(y)=p(z)&\ \Longrightarrow\ f_d(f_x(z))=f_{d'}(f_y(z)),\\
 s(x)=s(y)&\ \Longrightarrow\ r(d)=j(f_d(r(x)),f_{d'}(r(y))),\\
 \defd{b}&\ \Longrightarrow\ r(x)=r(y),\\
 r(x)=r(y)&\ \Longrightarrow\ r(b)=s(x),\ s(b)=s(b'),\\
 r(x)=r(y)&\ \Longrightarrow\
       f_x(f_b(s(b)))=m(f_x(s(x)),f_y(s(y))).
\end{align*}

\begin{lemma}\label{lem:template}
The partial algebra $\R$ satisfies $\HH$.
\end{lemma}
\begin{proof}
The edges are determined by their endpoints. The lattice at $v_i$
is the initial segment $\{k\in\two:k\leq i\}$, with its two lattice
operations. The action of $e_{ij}$ on this segment is inclusion,
which sends its top to the target top only when $i=j$. These facts
and the domains in~\eqref{eq:table} verify the first two groups.
For edges $e_{ij},e_{i\ell}$ the two paths completed by $D$ end
at $v_{\max(j,\ell)}$. Both composites preserve the lattice index.
In the common target lattice the images of the two intermediate
tops have indices $j,\ell$, so their join has index $\max(j,\ell)$.
For $e_{ji},e_{\ell i}$ the edges supplied by $B$ start at
$v_{\min(j,\ell)}$. The image of this top has index $\min(j,\ell)$,
the meet of the images of the other two tops. These are all the
cases in the last group.
\end{proof}

\subsection{Translation into ordinary identities}\label{sec:translation}
For a clause $\alpha$ list its distinct variables as $x_1,\ldots,x_m$
in the order inherited from $x,y,z$. Write its premises as
$\ee{u_i}{v_i}$ for $1\leq i\leq l$ and its conclusion as
$\ee{w}{w'}$, expanding all abbreviations. Every clause here uses
$x$. Form the unary term context
\[
 C_\alpha=G_{x_1}\circ\cdots\circ G_{x_m}\circ
             G_{q(u_1,v_1)}\circ\cdots\circ G_{q(u_l,v_l)}.
\]
The first 41 identities of $\Sigma$ are
\begin{equation}\label{eq:translation}
 C_\alpha(x_1)=C_\alpha\bigl(G_{q(w,w')}(x_1)\bigr)
                     \qquad(\alpha\in\HH).
\end{equation}
For example, the translation of $\defd{s(x)}\Rightarrow\defd{r(x)}$
is
\[
 g(x,g(q(s(x),s(x)),x))=
 g(x,g(q(s(x),s(x)),g(q(r(x),r(x)),x))).
\]

The five identities \eqs{41}{45} are
\begin{equation}\label{eq:gate}
\begin{gathered}
 G_x(x)=x,\qquad G_x(G_x(y))=G_x(y),\qquad q(x,x)=x,\\
 G_{q(x,y)}(x)=q(x,y),\qquad G_{q(x,y)}(y)=q(x,y).
\end{gathered}
\end{equation}
For each argument place of each positive-arity operation $F$, including
$q$ and $g$, add the following two identities, using fresh distinct
variables in the other places.
\begin{equation}\label{eq:slots}
\begin{split}
 F(\ldots,\bot,\ldots)&=\bot,\\
 G_a(F(\ldots,x,\ldots))&=F(\ldots,G_a(x),\ldots).
\end{split}
\end{equation}
Here $a$ is also fresh. The $3+2\cdot7=17$ places give the remaining
34 identities \eqs{46}{79}. This specifies all of $\Sigma$.
The list has 80 distinct entries. We make no claim of irredundancy.

\begin{lemma}\label{lem:translate}
For every partial algebra $\PP$, one has
$\fl{\PP}\models\Sigma$ if and only if $\PP\models\HH$.
In particular, $\A\models\Sigma$.
\end{lemma}
\begin{proof}
Equations \eqref{eq:gate} and \eqref{eq:slots} hold in every flat
extension. For an assignment in $\PP$, induction on terms shows that
the flat value of a partial term is its original value if defined,
and $\bot$ otherwise. If a variable occurring in $\alpha$ is assigned $\bot$ or a premise is false,
one of the maps in $C_\alpha$ has constant value $\bot$, and both
sides of~\eqref{eq:translation} are $\bot$. Otherwise $C_\alpha$
acts as the identity and $x_1$ is nonzero. The right-hand side equals
$x_1$ exactly when $w,w'$ have the same nonzero value, which is
precisely the partial conclusion. Apply Lemma~\ref{lem:template}.
\end{proof}

\subsection{Why it suffices to consider flat models}
The identities must control all total algebras of the signature,
including those in which $q$ and $g$ are arbitrary operations at the
outset. The next lemma achieves this for finite models.

\begin{lemma}\label{lem:flat}
Let $\M$ be a finite model of $\Sigma$ with at least two elements.
Either $\M$ is a flat extension of a partial model of $\HH$ up to
isomorphism, or $\M$ embeds into a product of two proper quotients
of itself.
\end{lemma}
\begin{proof}
Fix $a\neq\bot$. Equations \eqref{eq:gate} and \eqref{eq:slots}
make $G_a$ an idempotent endomorphism. Indeed it fixes $\bot$, and
moving $G_a$ out of every argument of an $r$-ary operation produces
$G_a^r$ outside that operation, which equals $G_a$ for $r\geq1$.

Let $I$ be the fixed point set of $G_a$. It contains $\bot$ and $a$.
If any argument of $F$ belongs to $I$, the second equation
in~\eqref{eq:slots} gives $G_a(F(\ldots))=F(\ldots)$. Thus the
equivalence relation $\rho$ with $I$ as its only nonsingleton block
is a congruence. Indeed changing an entry within $I$ keeps both
outputs in $I$. Since $G_a$ is injective on $I$,
$\rho\cap\ker G_a$ is the diagonal. If $G_a$ is not the identity,
then $x\neq G_a(x)$ for some $x$, and these two elements have the
same image under $G_a$. Both congruences are then nontrivial, and
the natural map
\[
            \M\longrightarrow \M/\rho\times\M/\ker G_a
\]
is injective. Both quotients have fewer elements than $\M$.

It remains to consider the case in which every $G_a$ with
$a\neq\bot$ is the identity. This gives the stipulated operation $g$,
and if $q(x,y)\neq\bot$, the last two equations of~\eqref{eq:gate}
give $x=q(x,y)=y$. Together with $q(x,x)=x$ this determines $q$.
Remove $\bot$, forget $q,g$, and declare an operation undefined
wherever its value was $\bot$. By absorption this recovers a partial
algebra whose flat extension is $\M$. Lemma~\ref{lem:translate}
finishes the proof.
\end{proof}

\section{Finite partial models}\label{sec:finite}

Fix a finite partial model $\PP$ of $\HH$. We first extract its
graph and lattices. The first group of clauses gives $V=E\cap T$.
Both $s$ and $r$ have domain $E$ and take values in $V$. An edge
$e$ is determined by its source $s(e)$ and target $r(e)$. Every
$u\in V$ is its own identity edge, and $p(u)=u$. In particular a
loop at $u$ must be $u$.

For $u\in V$ put $L_u=\{x\in T:p(x)=u\}$. By the second group of
clauses, $m,j$ are defined exactly on pairs in a common $L_u$ and
give it the structure of a distributive lattice with greatest element
$u$. We write $\wedge,\vee$ for its operations. An edge
$e\colon u\to v$ acts by a lattice embedding
\[
                         f_e\colon L_u\longrightarrow L_v.
\]
Indeed the domain and range clauses specify a total map on this
fibre. Clauses \lab{16} and \lab{24} give preservation of
$m$ and $j$, and \lab{30} gives injectivity. The map
$f_u$ is the identity. If $e\ne u$, then $f_e(u)<v$ by \lab{31}.
Every element of $f_e[L_u]$ is at most $f_e(u)$, so $v$ is missed.
Here finiteness gives the key inequality
\begin{equation}\label{eq:growth}
       e\colon u\to v,\quad e\neq u
        \quad\Longrightarrow\quad |L_u|<|L_v|.
\end{equation}

\subsection{The two completions}
For two edges with common source, $D$ supplies the remaining sides
of the left square below. For two edges with common target, $B$
supplies the remaining sides of the right square.
\[
\begin{tikzcd}[column sep=large,row sep=large]
 u \arrow[r,"e"]\arrow[d,"h"'] & v \arrow[d,"{D(e,h)}"]\\
 w \arrow[r,"{D(h,e)}"'] & z
\end{tikzcd}
\hspace{4em}
\begin{tikzcd}[column sep=large,row sep=large]
 y \arrow[r,"{B(e,h)}"]\arrow[d,"{B(h,e)}"'] & v \arrow[d,"e"]\\
 w \arrow[r,"h"'] & z
\end{tikzcd}
\]
The domains are exact. For example, equal sources force $D(x,y)$
to be defined since the conclusion $s(D(x,y))=r(x)$ requires both
terms to be defined. The conclusions involving $r(B(x,y))$,
$p(m(x,y))$, $p(j(x,y))$ and $p(f_x(y))$ work in the same way for the other
binary operations. Every input and output of a defined operation
lies in $E\cup T$.

The two composites
$L_u\to L_z$ in the left square agree on all of $L_u$. In the right
square we only use the prescribed value of the image of $y$ along
the top and right edges. No operation composing edges is assumed.

\begin{lemma}\label{lem:sink}
Each connected component of the underlying undirected graph has a
unique sink $c$, where a sink has no outgoing nonidentity edge. From
every $u$ in that component there is a directed path to $c$, and
the composite lattice embedding $J_u\colon L_u\to L_c$ along such
a path is independent of the path.
\end{lemma}
\begin{proof}
Discard identity edges when measuring path length. By
\eqref{eq:growth} the lengths of paths starting at any fixed vertex
are bounded. Induct on their maximum. At a sink the path of length
zero gives the identity. Otherwise one can follow a path of maximal
length to a sink. To compare any two paths to sinks, let $e,h$ be
their first nonidentity edges, as in the left square. Both $v$ and
$w$ have smaller maximum length. Each has a path to the sink reached
from $z$, using the displayed completion edges, which may be
identities. The induction hypothesis therefore identifies the two
sinks and allows both composites to be calculated through $z$.
Commutativity of the square gives equality of the composites out of
$L_u$. Finally, the sink is the same at the endpoints of every
edge, so it is common to the whole component.
\end{proof}

Work in one component and put $\tau_v=J_v(v)\in L_c$. For every
edge $e\colon v\to w$ we have $J_v=J_w f_e$. Consequently
$\tau_v\leq\tau_w$, with strict inequality for every nonidentity
edge, since $J_w$ is an order embedding. Applying $J_z$ to the
top-element equations \lab{36} and \lab{40} gives, respectively,
\begin{equation}\label{eq:tops}
           \tau_z=\tau_v\vee\tau_w,\qquad
           \tau_y=\tau_v\wedge\tau_w.
\end{equation}
For instance, in the right square $J_z f_e f_{B(e,h)}(y)=J_y(y)$.
Only preservation of the two binary lattice operations is needed.

\begin{lemma}\label{lem:vertices}
If $v,w$ are in the same component and $\tau_v=\tau_w$, then $v=w$.
\end{lemma}
\begin{proof}
Write $t_0=\tau_v=\tau_w$. Place paths from $v,w$ to $c$ along
the top and right sides of a rectangular grid, respectively. Direct
all horizontal edges to the right and all vertical edges upwards.
Every vertex already present has $\tau$-value at least $t_0$.

Starting at the upper right, fill the top row of squares from right
to left, then the next row in the same order, and so on. Each square
already has its top and right edges, with a common target. Use $B$
on these edges to insert its bottom and left edges. By the meet
formula in~\eqref{eq:tops}, the new vertex still has value at least
$t_0$. The construction produces paths from the bottom left corner
$y$ to $v$ and $w$.
\begin{center}
\begin{tikzpicture}[x=1.28cm,y=0.67cm,>=Stealth]
\foreach \i in {0,1,2,3}{
  \foreach \j in {0,1,2}{\fill (\i,\j) circle[radius=1.35pt];}
  \foreach \j in {0,1}{\draw[->] (\i,\j+0.1)--(\i,\j+0.9);}
}
\foreach \i in {0,1,2}{
  \foreach \j in {0,1,2}{\draw[->] (\i+0.06,\j)--(\i+0.94,\j);}
  \draw[very thick,->] (\i+0.06,2)--(\i+0.94,2);
}
\foreach \j in {0,1}{\draw[very thick,->] (3,\j+0.1)--(3,\j+0.9);}
\node[left] at (0,2) {$v$};
\node[left] at (0,0) {$y$};
\node[right] at (3,2) {$c$};
\node[right] at (3,0) {$w$};
\node[align=left,anchor=west,font=\small] at (3.95,1)
 {The two original paths are in bold.\\
  Backward completion supplies a\\common predecessor.};
\end{tikzpicture}
\end{center}
Along each of these last two paths the values are nondecreasing
and end at $t_0$. They must be constant. Thus every edge of both
paths is an identity and $v=y=w$. If one of the original paths
has length zero, monotonicity and strictness on the other path
already give the conclusion.
\end{proof}

\section{Representation and the finite part}\label{sec:represent}
An operation on a product of partial algebras is defined exactly
when it is defined in every coordinate. A \emph{closed embedding}
is an injective map preserving defined values and reflecting
definedness. Every undefined application must therefore be undefined
in at least one coordinate.

\begin{lemma}\label{lem:cuts}
Maps $H\colon L\to\two$ preserving binary meets and joins separate
the elements of a finite distributive lattice $L$.
\end{lemma}
\begin{proof}
Suppose $b\nleq d$. Choose $a$ minimal subject to $a\leq b$ and
$a\nleq d$. If $a\leq x\vee y$, then
$a=(a\wedge x)\vee(a\wedge y)$. If both terms on the right were
strictly below $a$, both would lie below $d$ by minimality. Thus
$a\leq x$ or $a\leq y$. The function with $H(x)=1$ exactly when
$a\leq x$ preserves joins, preserves meets and separates $b$ from
$d$. Interchanging the elements if necessary covers every unequal
pair.
\end{proof}

\begin{proposition}\label{prop:rep}
Every finite partial model $\PP$ of $\HH$ has a closed embedding
into a nonempty finite power of $\R$.
\end{proposition}
\begin{proof}
Independently for each component with sink $c$, choose a lattice
homomorphism $H\colon L_c\to\two$ for the two binary operations.
The constant maps are allowed. Set $\lambda(v)=H(\tau_v)$ using
the choice for the component of $v$. Each system of choices gives
a coordinate $\varphi$ on $E\cup T$ by
\begin{equation}\label{eq:coord}
\begin{aligned}
 \varphi(v)&=v_{\lambda(v)} &&(v\in V),\\
 \varphi(e)&=e_{\lambda(u),\lambda(v)} &&(e\colon u\to v),\\
 \varphi(x)&=x_{\lambda(v),\,H(J_v(x))} &&(x\in L_v).
\end{aligned}
\end{equation}
The inequalities $\tau_u\leq\tau_v$ and $J_v(x)\leq\tau_v$
make the indices valid. All three prescriptions at a vertex agree.
Extend each coordinate by arbitrary, independent values in $R$ on
$P\setminus(E\cup T)$.

Each coordinate preserves the defined values of the unary operations
by construction, and of $m,j$ because $H$ and $J_v$ preserve the
lattice operations. The equality $J_u=J_v f_e$ gives preservation
of $f$. In the left square of Section~\ref{sec:finite} one has
$\lambda(z)=\max(\lambda(v),\lambda(w))$ by~\eqref{eq:tops}.
Since $D(e,h)$ goes from $v$ to $z$, this proves preservation of
$D$. The meet formula gives the corresponding minimum for the source
of $B(e,h)$, proving preservation of $B$.

Use all these coordinates. There are finitely many and at least one,
even if there are no vertices. We check separation and reflection
explicitly.
\begin{itemize}
\item Within a component, Lemmas~\ref{lem:vertices} and~\ref{lem:cuts}
separate distinct vertices. Between components, constant choices
suffice. Distinct edges are then separated by an endpoint. Two
lattice elements at different vertices are separated by $p$.
Within one fibre use injectivity of $J_v$ and Lemma~\ref{lem:cuts}.
\item For a nonidentity edge $e\colon u\to v$, strictness
$\tau_u<\tau_v$ gives a coordinate with $\varphi(e)=a$. Thus it
does not have lattice type in every coordinate. For $x\in L_v$
with $x\neq v$, strictness $J_v(x)<\tau_v$ gives a coordinate
with $\varphi(x)=t$. Thus it does not have edge type in every
coordinate. An element of neither type can be sent to $a$ in one
coordinate and $t$ in another. This reflects both types and
distinguishes elements of different types. Independent choices
also separate distinct elements of neither type.
\item For $s,r,p$, reflection now follows from the types. The
remaining domains are equality tests on vertices once the types
are correct. For $m,j$ the two lattice vertices must agree.
For $f$ the source must equal the lattice vertex. For $D$ the
sources must agree and for $B$ the targets must agree. A failed
equality is detected by a coordinate separating the two vertices.
\end{itemize}
This proves closedness as well as injectivity.
\end{proof}

\begin{lemma}\label{lem:collapse}
If $\PP$ admits a closed embedding into $\R^I$ for a nonempty
set $I$, then $\fl{\PP}\in\V(\A)$. Neither $\PP$ nor $I$ is required
to be finite.
\end{lemma}
\begin{proof}
In $\A^I$ collapse to a single element all tuples having a $\bot$
coordinate, leaving every other tuple in a singleton class.
This is a congruence because each positive-arity operation absorbs
$\bot$ in every argument. In the quotient, $q$ of two distinct
nonzero tuples is zero, since the tuples differ somewhere, and $g$
with a nonzero first argument returns its second argument.
For each old operation the class of the output tuple is nonzero
exactly when the partial operation is defined in every coordinate. By
closedness this happens exactly on the original domain. Extending
the embedding by sending $\bot$ to the collapsed class therefore
embeds $\fl{\PP}$ in this quotient. Its inverse image under the
quotient map is a subalgebra of $\A^I$ mapping onto $\fl{\PP}$.
\end{proof}

\begin{proof}[Proof of the equivalences in Theorem~\ref{thm:main}\,\ref{it:finite}]
For a finite model $\M$ of $\Sigma$, induct on $|M|$. The one-element
algebra is a quotient of $\A$. In the flat case of
Lemma~\ref{lem:flat}, use Proposition~\ref{prop:rep} and
Lemma~\ref{lem:collapse}. In the other case both smaller quotients
satisfy $\Sigma$, and the induction hypothesis puts them in
$\V(\A)$. So their product and its subalgebra $\M$ belong to
$\V(\A)$. Conversely every member of $\V(\A)$ belongs to
$\W_3(\A)$, and every member of $\W_3(\A)$ satisfies $\Sigma$ by
Lemma~\ref{lem:translate} and the variable count. The last equivalence
is Lemma~\ref{lem:birkhoff}.
\end{proof}

\clearpage
\section{Infinite witnesses at every variable bound}\label{sec:infinite}

\subsection{A cycle of embeddings}
For $n\geq 1$ use indices in $\mathbb Z/n\mathbb Z$. At $u_i$
take the chain
\[
 L_{u_i}=\{(i,z):z\in\mathbb Z,\ z\leq0\},
 \qquad u_i=(i,0),
\]
ordered by the second coordinate. Each $u_i$ is its own identity
edge. Adjoin $n$ distinct new elements
$a_i\colon u_i\to u_{i+1}$. In particular $a_0\ne u_0$ even for
$n=1$.

Define a partial algebra $\PP_n$ on these elements. The unary
operations have the same roles as before, with $s,r$ giving the
endpoints of edges and $p(i,z)=u_i$. Use minimum and maximum for
$m,j$ within a common chain. The action is defined exactly by
\[
 f_{u_i}(i,z)=(i,z),\qquad f_{a_i}(i,z)=(i+1,z-1)\qquad(z\leq 0).
\]
For each $a=a_i\colon u\to v$ use the following tables, with the
first argument indexing rows.
\begin{equation}\label{eq:local}
\begin{array}{c|cc}
 D&u&a\\ \hline
 u&u&a\\
 a&v&v
\end{array}
\qquad\qquad
\begin{array}{c|cc}
 B&v&a\\ \hline
 v&v&a\\
 a&u&u
\end{array}
\end{equation}
All values left unspecified are undefined. Put $\B_n=\fl{\PP_n}$.
We do not assume that $\PP_n$ satisfies $\HH$. Indeed, for $n=1$
two different edges have the same endpoints.

The $a_i$ generate $\B_n$. Taking their sources gives all the
vertices. For $d\geq 0$, starting at $u_{i-d}$ and following $d$
successive new edges gives $(i,-d)$. The constant supplies $\bot$.
Thus $\B_n$ is countably infinite and $n$-generated.

\subsection{Deleting a distinguished edge}
No operation creates an $a_i$ absent from its arguments. This follows
from~\eqref{eq:local} for $D,B$, from the definition of $q,g$ for
those two operations, and from the ranges of the others. Hence
deleting just one distinguished edge, leaving its endpoints and
all the lattice elements in place, gives a subalgebra.

\begin{lemma}\label{lem:path}
Each such subalgebra belongs to $\V(\A)$.
\end{lemma}
\begin{proof}
Relabel the remaining path by $0,1,\ldots,n-1$ in its directed
order, starting just after the missing edge. Now the only
nonidentity edges are $a_i\colon u_i\to u_{i+1}$ for $0\leq i<n-1$.
The case $n=1$ gives a single vertex with its whole chain. Give
$(i,z)$ the integer coordinate $i+z$. Transport preserves this
coordinate, since $(i+1)+(z-1)=i+z$.

\begin{center}
\begin{tikzpicture}[>=Stealth,x=2.0cm,y=0.60cm,every node/.style={font=\small}]
\foreach \i in {0,1,2,3}{
  \draw[densely dotted] (\i,-2.48)--(\i,\i);
  \foreach \j in {-2,...,\i}{\fill (\i,\j) circle[radius=1.55pt];}
  \node[above] at (\i,\i+0.07) {$u_{\i}$};
}
\foreach \i in {0,1,2}{
 \foreach \j in {-2,...,\i}{
   \draw[->] (\i+0.04,\j)--(\i+0.96,\j);
 }
}
\draw[dashed,semithick] (0.22,0.58)--(3.2,0.58);
\node[anchor=west,align=left] at (3.28,0.58)
  {The cut $d=1$ selects\\the points above this line.};
\foreach \j in {0,-1,-2}{\node[anchor=east] at (-0.12,\j) {$\j$};}
\end{tikzpicture}
\end{center}

For $d\in\mathbb Z$ put $H_d(b)=1$ if $b\geq d$, and $H_d(b)=0$
otherwise. The coordinate corresponding to $d$ sends
\[
 u_i\longmapsto v_{H_d(i)},\qquad
 (i,z)\longmapsto x_{H_d(i),\,H_d(i+z)},\qquad
 a_i\longmapsto e_{H_d(i),\,H_d(i+1)} .
\]
These prescriptions preserve $s,r,p$. Each $H_d$ preserves minimum
and maximum, and invariance of $i+z$ gives preservation of $f$.
At every vertex the inherited tables give
$D(u_i,u_i)=B(u_i,u_i)=u_i$, and the images satisfy the same
equations. This covers both ends of the path, including $n=1$.
Every other defined pair for $D,B$ contains a surviving arrow
$u\to v$ and falls under its local tables. Write $\alpha\leq\beta$
for the endpoint bits. If $\alpha=\beta$, all three labels map to
one vertex. If $\alpha<\beta$, the two tables~\eqref{eq:local}
are exactly the tables in $\R$ for $v_0,a,v_1$. Since no two
distinct surviving arrows share a source or a target, these cases
cover every pair of edges with a common source for $D$ or a common
target for $B$.

The cuts separate different vertices and different elements in
one chain. For an edge $a_i$, the cut $d=i+1$ gives $a$. For
$(i,z)$ with $z<0$, the cut $d=i$ gives $t$. Thus edge and lattice
types are reflected. As in Proposition~\ref{prop:rep}, all domain
conditions reduce to types and equalities of vertices, so this
is a closed embedding into $\R^{\mathbb Z}$. Now apply
Lemma~\ref{lem:collapse}.
\end{proof}

\subsection{Detecting a full circuit}
Every proper subalgebra of $\B_n$ omits at least one of the $a_i$,
since together they generate $\B_n$. Hence it belongs to $\V(\A)$
by Lemma~\ref{lem:path}. Moreover, an assignment to fewer than $n$
variables misses at least one $a_i$, so all term evaluations on that
assignment take place in a subalgebra as in the lemma. This includes
the empty assignment when $n=1$. Thus $\B_n\in\W_{n-1}(\A)$.

Using subscripts modulo $n$, put
\[
 t_i=q(r(y_i),s(y_{i+1})),\qquad
 C=G_{t_0}\circ\cdots\circ G_{t_{n-1}} .
\]
Consider the $n$-variable identity
\begin{equation}\label{eq:circuit}
 C\bigl(r(y_{n-1})\bigr)=C\bigl(f(y_{n-1},s(y_{n-1}))\bigr).
\end{equation}
If any $t_i$ evaluates to $\bot$ in $\A$, both sides are $\bot$.
Otherwise the $y_i$ are edges with matching endpoints and form a
closed walk in the ordered set $0<1$. Since every edge points weakly
upward, they are all identity edges. The last one therefore takes
its source to its target. This proves~\eqref{eq:circuit} in $\A$.
In $\B_n$ assign $a_i$ to $y_i$. All tests succeed, so the two sides
are $(0,0)$ and $(0,-1)$, respectively. Thus $\B_n\notin\W_n(\A)$.

Finally, let a congruence on $\B_n$ identify $x\ne y$, where we may
assume $x\ne\bot$. It identifies $q(x,x)=x$ with $q(x,y)=\bot$.
Consequently it identifies $g(x,z)=z$ with $g(\bot,z)=\bot$ for
every $z$. This proves simplicity and completes the proof of
Theorem~\ref{thm:main}\ref{it:inf}. In particular every homomorphism
from $\B_n$ into a finite algebra is constant.

\begin{corollary}\label{cor:nobasis}
For every finite $\Gamma\subseteq\Id(\A)$ there is an algebra on
$\mathbb N$ satisfying $\Gamma\cup\Sigma$ and failing an identity of
$\A$. Hence the identities of $\A$ have no finite basis in ordinary
equational logic.
\end{corollary}
\begin{proof}
Take $k\geq 3$ bounding the number of distinct variables on each
line of $\Gamma$. Transport the operations of $\B_{k+1}$ along any
bijection with $\mathbb N$. The resulting algebra satisfies
$\Gamma\cup\Sigma$ and fails~\eqref{eq:circuit} for $n=k+1$.
Satisfaction of identities is preserved by all the rules of
equational logic. In particular, substituting terms amounts to
evaluating the original identity on the values of those terms.
Thus no derivation from $\Gamma$ can yield the failed identity.
\end{proof}

\clearpage
\section{Sharp bounds and finite witnesses}\label{sec:bounds}
\subsection{Three variables are necessary on the finite side}
On the four-element set $\{\bot,b,c,d\}$ take both $q$ and $g$ to
be the same commutative idempotent operation $\ast$ with absorbing
element $\bot$ and
\[
       b\ast c=b,\qquad c\ast d=c,\qquad d\ast b=d .
\]
Take all other operations to have constant value $\bot$.

Call this algebra $\M$. We have $(b\ast c)\ast d=d$ and
$b\ast(c\ast d)=b$. In $\A$, the operation $g$ is associative,
as both bracketings return $\bot$ if one input is $\bot$ and return
the last input otherwise. Hence $\M\notin\V(\A)$.

Let $\PP$ be a one-element partial algebra in the signature of $\R$,
with all operations undefined. Map its element to $(a,t)\in\R^2$.
The second coordinate makes $s,r,D,B$ undefined, and the first
makes $p,m,j$ undefined. The operation $f$ is undefined in both
coordinates on the repeated pair. This is a closed embedding,
so $\fl{\PP}\in\V(\A)$ by Lemma~\ref{lem:collapse}. This algebra
is a two-element chain $\bot<1$ with $q,g$ both minimum and all
other operations constantly $\bot$.

Any two elements of $\M$, together with $\bot$, form a subalgebra
with at most three elements, ordered as a chain by $\ast$. This
subalgebra embeds in the following subalgebra of $(\fl{\PP})^2$,
with the bottom element preserved.
\[
        (\bot,\bot)<(\bot,1)<(1,1).
\]
Hence $\M\in\W_2(\A)$. Any proposed axiomatization of the finite
part must hold in $\A$ itself. If every identity in it used at most
two variables, it would hold in $\M$, a contradiction. This proves
the remaining assertion of Theorem~\ref{thm:main}\ref{it:finite}.

\subsection{Bounds on generators}
Suppose $\M$ is generated by $d$ elements and belongs to $\W_d(\A)$.
Express the values of any assignment to the variables of an identity
of $\A$ by terms in the generators. Substitution gives an identity
in at most $d$ variables, so the original identity holds on the
chosen assignment. Thus $\M\in\V(\A)$. Also, the value of any term
on the generators depends only on the corresponding $d$-ary term
function of $\A$. It follows that
\begin{equation}\label{eq:bound}
                         |M|\leq 5^{5^d}.
\end{equation}
In particular, four is the least possible size of a member of
$\W_2(\A)$ outside $\V(\A)$. Every algebra of size at most three
is generated by at most two elements, since the constant supplies
one element.

For $k\geq 1$ the least number of generators of an infinite member
of $\W_k(\A)$ is therefore $k+1$, attained by $\B_{k+1}$. The class
$\W_3(\A)$ already has the bound~\eqref{eq:bound} for every finite
$d$-generated member and every $d\geq 1$, by
Theorem~\ref{thm:main}\ref{it:finite}.

In the terminology of \cite[\S1]{SW}, a finite algebra is
\emph{inherently nonfinitely based} ($\INFB$) if for every $k\geq1$
its variety of $k$-variable identities is not locally finite, that
is, contains an infinite finitely generated algebra. The finite
witness property $\INFBf$ requires that for each $k\geq1$ there be
a fixed $d$ for which that variety contains arbitrarily large
\emph{finite} $d$-generated algebras. Thus $\A$ is $\INFB$ and
fails $\INFBf$. This also gives an example of the kind asked for
by McNulty, Sz\'ekely and Willard \cite[\S2, Open Problem]{MSW}.

\clearpage
\section{Formal verification and provenance}\label{sec:verification}
The supplement uses Lean~4.24.0 and Mathlib v4.24.0.
In the file \lean{ES/FiveBasis.lean}, the theorem
\lean{ES.ExplicitFive.exact\_statement} gives the size of $\A$, the cardinality
of $\Sigma$, its three-variable bound, the characterization by
finite nonempty powers and the nonexistence of a finite basis for
$\HSP(\A)$. The formalization also proves Lemma~\ref{lem:birkhoff}.
In the namespace \lean{ES.ExplicitFive}, \lean{Audit.exact\_hsp}
uses $\HSP$ also in the finite characterization, \lean{Audit.naturals}
gives the witnesses on $\mathbb N$, and \lean{Wide.statement}
allows carriers in arbitrary universes.

Each pair has three variable slots, some of which may be unused.
As a separate check we matched the terms of Appendix~\ref{sec:list}
to \lean{five-equations.txt}. We parsed each pair into Lean term
constructors and checked definitional equality with its entry in
\lean{ES/FiveBasisList.lean} by reflexivity. The operation tables
agree with those checked by \lean{ES.TableCheck.Five.checked}.

The Lean proof constructs separating flat quotients directly.
Lemma~\ref{lem:flat} yields a proof by induction on size in the
finite case. For $n=k+1$ the cycle $\B_n$ is represented by
\lean{flat (FiveCycle.model k)}. Its variable bound is
\lean{ES.Small.rank\_gap}. In \lean{ES.Growth}, the results on
proper subalgebras, simplicity and finite witnesses are
\lean{five\_proper}, \lean{flat\_simple} and \lean{five\_gap}.

The commands
\begin{center}
\begin{tabular}{l}
\texttt{lake build ES.FiveVerified}\\
\texttt{lake env lean ES/FiveVerified.lean}
\end{tabular}
\end{center}
build the proofs and print the axiom dependencies of 28 declarations.
The only axioms in the combined output were
\lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}.
In a separate run we exported the dependency closure of these roots
with \href{https://github.com/leanprover/lean4export/tree/f7f95b22c1bff79cfbec7f32c13ced73a1b4fdcd}{\lean{lean4export}}.
The independent checker
\href{https://github.com/ammkrn/nanoda_lib/tree/7aa17cf6d5aca6a298db935f5a317076db2d1e25}{\lean{nanoda} 0.4.33}
accepted all 8,646 declarations in that export. It rejected a copy in
which an expression of the wrong type replaced the main proof.
A further run with nine additional roots, including
\lean{ES.Growth.flat\_simple}, checked 8,709 declarations in total.
The supplement contains the Lean sources and the 80 equations.
The external checker and the auxiliary comparison scripts were
used separately.

\paragraph{Funding.} This work was supported by JSPS KAKENHI Grant Number JP26K24500.

\paragraph{AI assistance.}
OpenAI Codex (model identifier \texttt{gpt-6.3-astra}, Persistent mode) was used extensively to develop the
construction and proofs, write and check the Lean formalization,
investigate the literature, prepare this manuscript and review the
arguments. The formal checks apply to the Lean declarations.
The argument in Sections~\ref{sec:algebra}--\ref{sec:bounds}
can be read independently of the software.

\clearpage
\appendix
\section{The 80 identities}\label{sec:list}
All variables are universally quantified. The first 41 lines are
the translations of the clauses in Section~\ref{sec:horn}.
The remaining 39 lines expand~\eqref{eq:gate} and~\eqref{eq:slots}.
The names at the left are the labels in the source supplement.

\begingroup
\small
\thinmuskip=1.5mu
\setlength{\parindent}{0pt}
\newcommand{\rowlabel}[1]{\makebox[2.9em][l]{\lab{#1}}}
\newcommand{\longrow}[3]{%
  \par\noindent\vbox{%
    \hbox to \linewidth{\rowlabel{#1}$#2$\hfil}%
    \hbox to \linewidth{\hspace{2.9em}$\mathord{=} \; #3$\hfil}}%
  \par\vskip 6.4pt}
\newcommand{\shortrow}[3]{%
  \par\noindent\rowlabel{#1}$#2=#3$\par\vskip 2.75pt}
\medskip
\textbf{Vertices, edges and the first lattice laws}\par\medskip

\longrow{00}{g(x,g(q(s(x),s(x)),x))}{g(x,g(q(s(x),s(x)),g(q(r(x),r(x)),x)))}
\longrow{01}{g(x,g(q(s(x),s(x)),x))}{g(x,g(q(s(x),s(x)),g(q(s(s(x)),s(x)),x)))}
\longrow{02}{g(x,g(q(s(x),s(x)),x))}{g(x,g(q(s(x),s(x)),g(q(s(r(x)),r(x)),x)))}
\longrow{03}{g(x,g(q(r(x),r(x)),x))}{g(x,g(q(r(x),r(x)),g(q(s(x),s(x)),x)))}
\longrow{04}{g(x,g(q(p(x),p(x)),x))}{g(x,g(q(p(x),p(x)),g(q(s(p(x)),p(x)),x)))}
\longrow{05}{g(x,g(q(s(x),x),x))}{g(x,g(q(s(x),x),g(q(r(x),x),x)))}
\longrow{06}{g(x,g(q(s(x),x),x))}{g(x,g(q(s(x),x),g(q(p(x),x),x)))}
\longrow{07}{g(x,g(q(s(x),s(x)),g(q(p(x),p(x)),x)))}{g(x,g(q(s(x),s(x)),g(q(p(x),p(x)),g(q(s(x),x),x))))}
\longrow{08}{g(x,g(y,g(q(s(x),s(y)),g(q(r(x),r(y)),x))))}{g(x,g(y,g(q(s(x),s(y)),g(q(r(x),r(y)),g(q(x,y),x)))))}
\longrow{09}{g(x,g(y,g(q(m(x,y),m(x,y)),x)))}{g(x,g(y,g(q(m(x,y),m(x,y)),g(q(p(x),p(y)),x))))}
\longrow{10}{g(x,g(y,g(q(p(x),p(y)),x)))}{g(x,g(y,g(q(p(x),p(y)),g(q(p(m(x,y)),p(x)),x))))}
\longrow{11}{g(x,g(q(p(x),p(x)),x))}{g(x,g(q(p(x),p(x)),g(q(m(x,x),x),x)))}
\longrow{12}{g(x,g(y,g(q(p(x),p(y)),x)))}{g(x,g(y,g(q(p(x),p(y)),g(q(m(x,y),m(y,x)),x))))}
\longrow{13}{g(x,g(y,g(q(p(x),p(y)),x)))}{g(x,g(y,g(q(p(x),p(y)),g(q(m(x,j(x,y)),x),x))))}
\longrow{14}{g(x,g(y,g(z,g(q(p(x),p(y)),g(q(p(y),p(z)),x)))))}{g(x,g(y,g(z,g(q(p(x),p(y)),g(q(p(y),p(z)),g(q(m(x,m(y,z)),m(m(x,y),z)),x))))))}
\longrow{15}{g(x,g(y,g(z,g(q(p(x),p(y)),g(q(p(y),p(z)),x)))))}{g(x,g(y,g(z,g(q(p(x),p(y)),g(q(p(y),p(z)),g(q(m(x,j(y,z)),j(m(x,y),m(x,z))),x))))))}
\longrow{16}{g(x,g(y,g(z,g(q(s(x),p(y)),g(q(p(y),p(z)),x)))))}{g(x,g(y,g(z,g(q(s(x),p(y)),g(q(p(y),p(z)),g(q(f(x,m(y,z)),m(f(x,y),f(x,z))),x))))))}
\longrow{17}{g(x,g(y,g(q(j(x,y),j(x,y)),x)))}{g(x,g(y,g(q(j(x,y),j(x,y)),g(q(p(x),p(y)),x))))}
\longrow{18}{g(x,g(y,g(q(p(x),p(y)),x)))}{g(x,g(y,g(q(p(x),p(y)),g(q(p(j(x,y)),p(x)),x))))}
\longrow{19}{g(x,g(q(p(x),p(x)),x))}{g(x,g(q(p(x),p(x)),g(q(j(x,x),x),x)))}

\clearpage
\textbf{Lattices, transport and completing squares}\par\medskip

\longrow{20}{g(x,g(y,g(q(p(x),p(y)),x)))}{g(x,g(y,g(q(p(x),p(y)),g(q(j(x,y),j(y,x)),x))))}
\longrow{21}{g(x,g(y,g(q(p(x),p(y)),x)))}{g(x,g(y,g(q(p(x),p(y)),g(q(j(x,m(x,y)),x),x))))}
\longrow{22}{g(x,g(y,g(z,g(q(p(x),p(y)),g(q(p(y),p(z)),x)))))}{g(x,g(y,g(z,g(q(p(x),p(y)),g(q(p(y),p(z)),g(q(j(x,j(y,z)),j(j(x,y),z)),x))))))}
\longrow{23}{g(x,g(y,g(z,g(q(p(x),p(y)),g(q(p(y),p(z)),x)))))}{g(x,g(y,g(z,g(q(p(x),p(y)),g(q(p(y),p(z)),g(q(j(x,m(y,z)),m(j(x,y),j(x,z))),x))))))}
\longrow{24}{g(x,g(y,g(z,g(q(s(x),p(y)),g(q(p(y),p(z)),x)))))}{g(x,g(y,g(z,g(q(s(x),p(y)),g(q(p(y),p(z)),g(q(f(x,j(y,z)),j(f(x,y),f(x,z))),x))))))}
\longrow{25}{g(x,g(q(p(x),p(x)),x))}{g(x,g(q(p(x),p(x)),g(q(m(x,p(x)),x),x)))}
\longrow{26}{g(x,g(q(p(x),p(x)),x))}{g(x,g(q(p(x),p(x)),g(q(j(x,p(x)),p(x)),x)))}
\longrow{27}{g(x,g(y,g(q(f(x,y),f(x,y)),x)))}{g(x,g(y,g(q(f(x,y),f(x,y)),g(q(s(x),p(y)),x))))}
\longrow{28}{g(x,g(y,g(q(s(x),p(y)),x)))}{g(x,g(y,g(q(s(x),p(y)),g(q(p(f(x,y)),r(x)),x))))}
\longrow{29}{g(x,g(q(p(x),p(x)),x))}{g(x,g(q(p(x),p(x)),g(q(f(p(x),x),x),x)))}
\longrow{30}{g(x,g(y,g(z,g(q(f(x,y),f(x,z)),x))))}{g(x,g(y,g(z,g(q(f(x,y),f(x,z)),g(q(y,z),x)))))}
\longrow{31}{g(x,g(q(f(x,s(x)),r(x)),x))}{g(x,g(q(f(x,s(x)),r(x)),g(q(x,s(x)),x)))}
\longrow{32}{g(x,g(y,g(q(D(x,y),D(x,y)),x)))}{g(x,g(y,g(q(D(x,y),D(x,y)),g(q(s(x),s(y)),x))))}
\longrow{33}{g(x,g(y,g(q(s(x),s(y)),x)))}{g(x,g(y,g(q(s(x),s(y)),g(q(s(D(x,y)),r(x)),x))))}
\longrow{34}{g(x,g(y,g(q(s(x),s(y)),x)))}{g(x,g(y,g(q(s(x),s(y)),g(q(r(D(x,y)),r(D(y,x))),x))))}
\longrow{35}{g(x,g(y,g(z,g(q(s(x),s(y)),g(q(s(y),p(z)),x)))))}{g(x,g(y,g(z,g(q(s(x),s(y)),g(q(s(y),p(z)),g(q(f(D(x,y),f(x,z)),f(D(y,x),f(y,z))),x))))))}
\longrow{36}{g(x,g(y,g(q(s(x),s(y)),x)))}{g(x,g(y,g(q(s(x),s(y)),g(q(r(D(x,y)),j(f(D(x,y),r(x)),f(D(y,x),r(y)))),x))))}
\longrow{37}{g(x,g(y,g(q(B(x,y),B(x,y)),x)))}{g(x,g(y,g(q(B(x,y),B(x,y)),g(q(r(x),r(y)),x))))}
\longrow{38}{g(x,g(y,g(q(r(x),r(y)),x)))}{g(x,g(y,g(q(r(x),r(y)),g(q(r(B(x,y)),s(x)),x))))}
\longrow{39}{g(x,g(y,g(q(r(x),r(y)),x)))}{g(x,g(y,g(q(r(x),r(y)),g(q(s(B(x,y)),s(B(y,x))),x))))}
\longrow{40}{g(x,g(y,g(q(r(x),r(y)),x)))}{g(x,g(y,g(q(r(x),r(y)),g(q(f(x,f(B(x,y),s(B(x,y)))),m(f(x,s(x)),f(y,s(y)))),x))))}

\clearpage
\begin{minipage}[t]{0.515\linewidth}
\normalsize
\textbf{The last 39 identities}\par\smallskip
\small
The first five give laws for $q,g$. The other
34 concern $G_x$ and $\bot$ in each argument
of every positive-arity operation.\par\medskip
\normalsize

\shortrow{41}{g(x,x)}{x}
\shortrow{42}{g(x,g(x,y))}{g(x,y)}
\shortrow{43}{q(x,x)}{x}
\shortrow{44}{g(q(x,y),x)}{q(x,y)}
\shortrow{45}{g(q(x,y),y)}{q(x,y)}
\shortrow{46}{s(\bot)}{\bot}
\shortrow{47}{g(x,s(y))}{s(g(x,y))}
\shortrow{48}{r(\bot)}{\bot}
\shortrow{49}{g(x,r(y))}{r(g(x,y))}
\shortrow{50}{p(\bot)}{\bot}
\shortrow{51}{g(x,p(y))}{p(g(x,y))}
\shortrow{52}{m(\bot,z)}{\bot}
\shortrow{53}{g(x,m(y,z))}{m(g(x,y),z)}
\shortrow{54}{m(y,\bot)}{\bot}
\shortrow{55}{g(x,m(y,z))}{m(y,g(x,z))}
\shortrow{56}{j(\bot,z)}{\bot}
\shortrow{57}{g(x,j(y,z))}{j(g(x,y),z)}
\shortrow{58}{j(y,\bot)}{\bot}
\shortrow{59}{g(x,j(y,z))}{j(y,g(x,z))}
\shortrow{60}{f(\bot,z)}{\bot}
\shortrow{61}{g(x,f(y,z))}{f(g(x,y),z)}
\shortrow{62}{f(y,\bot)}{\bot}
\shortrow{63}{g(x,f(y,z))}{f(y,g(x,z))}
\shortrow{64}{D(\bot,z)}{\bot}
\shortrow{65}{g(x,D(y,z))}{D(g(x,y),z)}
\shortrow{66}{D(y,\bot)}{\bot}
\shortrow{67}{g(x,D(y,z))}{D(y,g(x,z))}
\shortrow{68}{B(\bot,z)}{\bot}
\shortrow{69}{g(x,B(y,z))}{B(g(x,y),z)}
\shortrow{70}{B(y,\bot)}{\bot}
\shortrow{71}{g(x,B(y,z))}{B(y,g(x,z))}
\shortrow{72}{q(\bot,z)}{\bot}
\shortrow{73}{g(x,q(y,z))}{q(g(x,y),z)}
\shortrow{74}{q(y,\bot)}{\bot}
\shortrow{75}{g(x,q(y,z))}{q(y,g(x,z))}
\shortrow{76}{g(\bot,z)}{\bot}
\shortrow{77}{g(x,g(y,z))}{g(g(x,y),z)}
\shortrow{78}{g(y,\bot)}{\bot}
\shortrow{79}{g(x,g(y,z))}{g(y,g(x,z))}
\end{minipage}\hfill
\begin{minipage}[t]{0.46\linewidth}
\normalsize
\textbf{Operation tables of $\A$}\par\smallskip
\small
For each binary operation the row
gives the first input. The constant is
$\bot$. See Section~\ref{sec:algebra}.\par\medskip
\centering
\setlength{\arraycolsep}{5pt}
\renewcommand{\arraystretch}{1.01}
\(\begin{array}{c|ccccc}
x & \bot & v_0 & v_1 & a & t\\ \hline
s & \bot & v_0 & v_1 & v_0 & \bot\\
r & \bot & v_0 & v_1 & v_1 & \bot\\
p & \bot & v_0 & v_1 & \bot & v_1
\end{array}\)\par\medskip
\(\begin{array}{c|ccccc}
m & \bot & v_0 & v_1 & a & t\\ \hline
\bot & \bot & \bot & \bot & \bot & \bot\\
v_0 & \bot & v_0 & \bot & \bot & \bot\\
v_1 & \bot & \bot & v_1 & \bot & t\\
a & \bot & \bot & \bot & \bot & \bot\\
t & \bot & \bot & t & \bot & t
\end{array}\)\par\medskip
\(\begin{array}{c|ccccc}
j & \bot & v_0 & v_1 & a & t\\ \hline
\bot & \bot & \bot & \bot & \bot & \bot\\
v_0 & \bot & v_0 & \bot & \bot & \bot\\
v_1 & \bot & \bot & v_1 & \bot & v_1\\
a & \bot & \bot & \bot & \bot & \bot\\
t & \bot & \bot & v_1 & \bot & t
\end{array}\)\par\medskip
\(\begin{array}{c|ccccc}
f & \bot & v_0 & v_1 & a & t\\ \hline
\bot & \bot & \bot & \bot & \bot & \bot\\
v_0 & \bot & v_0 & \bot & \bot & \bot\\
v_1 & \bot & \bot & v_1 & \bot & t\\
a & \bot & t & \bot & \bot & \bot\\
t & \bot & \bot & \bot & \bot & \bot
\end{array}\)\par\medskip
\(\begin{array}{c|ccccc}
D & \bot & v_0 & v_1 & a & t\\ \hline
\bot & \bot & \bot & \bot & \bot & \bot\\
v_0 & \bot & v_0 & \bot & a & \bot\\
v_1 & \bot & \bot & v_1 & \bot & \bot\\
a & \bot & v_1 & \bot & v_1 & \bot\\
t & \bot & \bot & \bot & \bot & \bot
\end{array}\)\par\medskip
\(\begin{array}{c|ccccc}
B & \bot & v_0 & v_1 & a & t\\ \hline
\bot & \bot & \bot & \bot & \bot & \bot\\
v_0 & \bot & v_0 & \bot & \bot & \bot\\
v_1 & \bot & \bot & v_1 & a & \bot\\
a & \bot & \bot & v_0 & v_0 & \bot\\
t & \bot & \bot & \bot & \bot & \bot
\end{array}\)\par\medskip
\(\begin{array}{c|ccccc}
q & \bot & v_0 & v_1 & a & t\\ \hline
\bot & \bot & \bot & \bot & \bot & \bot\\
v_0 & \bot & v_0 & \bot & \bot & \bot\\
v_1 & \bot & \bot & v_1 & \bot & \bot\\
a & \bot & \bot & \bot & a & \bot\\
t & \bot & \bot & \bot & \bot & t
\end{array}\)\par\medskip
\(\begin{array}{c|ccccc}
g & \bot & v_0 & v_1 & a & t\\ \hline
\bot & \bot & \bot & \bot & \bot & \bot\\
v_0 & \bot & v_0 & v_1 & a & t\\
v_1 & \bot & v_0 & v_1 & a & t\\
a & \bot & v_0 & v_1 & a & t\\
t & \bot & v_0 & v_1 & a & t
\end{array}\)\par
\end{minipage}
\endgroup

\begingroup
\footnotesize
\begin{thebibliography}{9}
\setlength{\itemsep}{1.5pt}
\bibitem{ES}
S. Eilenberg and M. P. Sch\"utzenberger,
On pseudovarieties,
\emph{Adv. Math.} \textbf{19} (1976), no.~3, 413--418.
\doi{10.1016/0001-8708(76)90029-3}.

\bibitem{HJ}
L. Ham and M. Jackson,
Finite model theory for pseudovarieties and universal algebra:
preservation, definability, and complexity,
\emph{J. Symbolic Logic}, First View, published online
4 December 2026, 1--40. \doi{10.1017/jsl.2026.10291}.

\bibitem{J}
M. Jackson,
Flat algebras and the translation of universal Horn logic to equational logic,
\emph{J. Symbolic Logic} \textbf{73} (2008), no.~1, 90--128.
\doi{10.2178/jsl/1208358744}.

\bibitem{MSW}
G. F. McNulty, Z. Sz\'ekely and R. Willard,
Equational complexity of the finite algebra membership problem,
\emph{Int. J. Algebra Comput.} \textbf{18} (2008), no.~8, 1283--1319.
\doi{10.1142/S0218196708004913}.

\bibitem{Sapir}
M. V. Sapir,
Sur la propri\'et\'e de base finie pour les pseudovari\'et\'es de
semigroupes finis,
\emph{C. R. Acad. Sci. Paris S\'er. I Math.} \textbf{306} (1988),
no.~20, 795--797.

\bibitem{SW}
S. Shaheen and R. Willard,
Algebras from finite group actions and a question of Eilenberg and Sch\"utzenberger,
\emph{J. Algebra} \textbf{631} (2023), 896--910.
\doi{10.1016/j.jalgebra.2023.05.014}.
\href{https://arxiv.org/abs/2212.00858}{arXiv:2212.00858}.
\end{thebibliography}
\endgroup
\end{document}